\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Yiheng Fang},
 pdftitle={The exact price of clustering in bin packing with a three-bin minimum}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\OPT}{OPT}
\newcommand{\levels}{\mathcal{M}}
\title{The exact price of clustering in bin packing\\with a three-bin minimum}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The price of clustering in bin packing is the worst-case ratio between
the cost of packing prescribed clusters separately and the cost of packing
all items together. We determine this ratio for unit bins when every
cluster requires at least three bins. The supremum is approximately
$1.93558827736190688807$. We express it exactly by a recurrence along
the sequence obtained by iterating $m\mapsto m(m+1)$ from $2$.
Finite instances in which every cluster requires exactly three bins
approach the supremum. The recurrence counts the fraction of slots
available for smaller items at each stage of the construction. It also
determines an item weight function for the upper bound. To prove that
every cluster has sufficient weight, we study minimal sets that cannot
fit in two bins. A forbidden interval of subset sums forces either a
threshold in subset cardinality or a gap between consecutive item sizes.
The resulting weight estimates match the construction and imply that
no finite instance attains the supremum.
\end{abstract}


\section{Introduction}

How much can the cost of a packing increase if items from different
clusters must occupy different bins? With no restriction on clusters
the ratio is unbounded, as $n$ singleton clusters of size $1/n$ show.
Even when each cluster requires two bins, $n$ clusters of $n+1$ items
of size $1/n$ cost $2n$ bins separately and $n+1$ together.
We determine the exact worst-case ratio for a minimum of three bins.

For a finite multiset $I$ of sizes in $(0,1]$, write $\sigma(I)=\sum_{x\in I}x$.
A bin $Y$ is feasible if $\sigma(Y)\le1$. Let $\OPT(I)$ be the minimum
number of feasible bins partitioning $I$. Treat equal copies as labelled.
For nonempty $I$ and partitions $\mathcal C$ of $I$ into clusters $X$
with $\OPT(X)\ge3$, define
\[
 P_3=\sup_{I,\mathcal C}\frac{\sum_{X\in\mathcal C}\OPT(X)}{\OPT(I)}.
\]

Azar, Emek, van Stee and Vainstein~\cite{azar2019} introduced this
comparison in studying bin packing with delays. Epstein~\cite{epstein2021}
obtained a lower bound of approximately $1.9355858244424$ and an upper
bound of $581/300$. The lower bound uses items just above and below
reciprocals. Epstein suggested continuing with clusters of $13$ items
near $1/7$ and $83$ near $1/42$ \cite[Section~2.1]{epstein2021}.
The upper bound uses piecewise linear weights and First Fit Decreasing.
Related clustering problems arise in open-end and cardinality-constrained
bin packing~\cite{epstein2022,epstein2023}.

For each integer $m\ge2$ put
\[
 a=m+1,\qquad b=m(m+1),\qquad r_m=\frac{m+2}{a(2m+1)}.
\]
Let $F$ be the unique bounded solution on these integers of
\begin{equation}\label{rec}
 F(m)=r_m(3+F(b)).
\end{equation}
Since $r_m=(1+1/a)/(2m+1)\le4/15$, the right side defines a contraction
on bounded sequences in the supremum norm. Hence the iterates $F_0=0$,
$F_{j+1}(m)=r_m(3+F_j(b))$ converge uniformly to $F$.

\begin{theorem}\label{main}
The price of clustering with a three-bin minimum is
\[
 \boxed{\displaystyle P_3=\frac32+\frac{F(2)}2}.
\]
In particular,
\[
 1.93558827736190688807<P_3<1.93558827736190688808.
\]
The supremum is unchanged if all cluster optima must equal three.
No finite instance attains it.
\end{theorem}

The identity $1/m=1/a+1/b$ guides both bounds. In the construction,
each slot of capacity just below $1/m$ receives an item near $1/a$.
We pair some of these items with items near $1/b$ and reserve a fraction
$r_m$ of all slots for copies of a smaller construction alongside the
first item. Conversely, we assign weights so that items of total size
below $1/m$ have weight below $F(m)$ at each level used.
The main difficulty is to prove that items requiring more than two
bins have weight at least three. If their total size is $2-d<2$, a
subset of size sum in $[1-d,1]$ would give a two-bin packing.
When consecutive sizes differ by at most $d$, exchanging one item
for its successor cannot cross this interval. A larger gap in a
minimal obstruction forces an item above $2d$ whose weight we can
bound separately. Averaging over triples of bins then handles all
cluster optima of at least three.

\section{Finite instances approaching the bound}

A \emph{slot at $m$} is a group of total size strictly less than $1/m$.
A \emph{system at $m$} consists of $T\ge1$ slots, possibly empty, and a
partition of their items into $q$ clusters of optimum three. Its value
is $3q/T$. Slots describe the global packing and may mix clusters.

For an integer $k\ge2$ and $0<(k-1)v<u<1/(k(k-1))$, form a cluster of
$k$ items of size $1/k+u$ and $k-1$ of size $1/k-v$. Call these
positive and negative $k$-items according to the perturbation.
The smallest $k$ sum to $1+u-(k-1)v>1$, whereas any $k-1$ fit.
Thus two bins are insufficient and groups of $k-1,k-1,1$ items suffice.

\begin{lemma}\label{slots}
Given a system of value $V$ in $T$ slots at $b$ and an integer $h\ge2$,
there is a system at $m$ of value
\[
 r_m(3+V)-\frac{3}{ha(2m+1)}.
\]
\end{lemma}
\begin{proof}
Make $h$ layers of $a(2m+1)T$ slots each. In each layer form $aT$
clusters at $k=a$, placing one item per slot. This gives $a^2T$
positive and $bT$ negative items per layer.

For each $1\le j<h$ form $T$ clusters at $k=b$. Pair their $(b-1)T$
negative items with distinct positive $a$-items of layer $j$ and
their $bT$ positive items with the negative $a$-items of layer $j+1$.
This leaves $(a^2-b+1)T=(m+2)T$ unpaired positive $a$-items in
each layer $j<h$ and at least that many in the last.
In each layer take $m+2$ copies of the given system, retaining their
clusters. Place each of the $(m+2)T$ copied slots with a distinct
unpaired positive $a$-item. Leave other unpaired items alone.

Index perturbations by $k$ and layer $j$. Starting with
$v_{a,1}=\varepsilon>0$, set $u_{a,j}=a v_{a,j}$ in every layer and
\[
 v_{b,j}=2u_{a,j},\quad u_{b,j}=b v_{b,j},\quad
 v_{a,j+1}=2u_{b,j}\qquad(j<h).
\]
In each new pair the negative perturbation dominates, giving load
below $1/a+1/b=1/m$. All new magnitudes are fixed multiples of
$\varepsilon$. Choose it so small that they satisfy the cluster bounds
and are below both $1/b$ and the minimum slack of the given slots
from $1/b$. This handles singletons and slots receiving copies.
Dividing the cost $3haT+3(h-1)T+h(m+2)TV$ by $ha(2m+1)T$ proves
the formula.
\end{proof}

\begin{proposition}\label{lower}
System values at $m$ approach $F(m)$ for every $m\ge2$.
In particular $P_3\ge3/2+F(2)/2$ even with all cluster optima three.
\end{proposition}
\begin{proof}
One empty slot realizes $F_0(m)$. If values at $b$ approach $F_j(b)$,
apply Lemma~\ref{slots} along that sequence with $h\to\infty$ to
approach $F_{j+1}(m)$. Thus the closure of the values at $m$ contains
every $F_j(m)$ and hence $F(m)$.

Replicate a system at $2$ of value $V$ to make its slot count $N$
arbitrarily large. Choose $\delta<1/2$ positive and below the minimum
slack from $1/2$, and take
\[
 0<\beta_1<\alpha_1<\beta_2<\alpha_2<\cdots<\beta_N<\alpha_N<\delta.
\]
For each $j$ add a cluster $1/2+\delta,1/2+\alpha_j,1/2-\beta_j$.
Every pair exceeds capacity. Globally put one $1/2+\delta$ in each
slot, pair $1/2+\alpha_j$ with $1/2-\beta_{j+1}$ for $j<N$, and pack
the remaining two items singly. The ratio is at least $N(3+V)/(2N+1)$.
Let $N\to\infty$ and then $V\to F(2)$.
\end{proof}

\section{Weights determined by the construction}

Put $L=3/2$. We assign weight $w(x)=Lx+B(x)$ to an item of size $x$,
extending $w$ and the bonus $B$ by addition. The levels used are
$\levels=\{2,6,42,1806,\ldots\}$, generated by $m\mapsto b$.
To bound slot weight by $F(m)$ we allow a bonus
\begin{equation}\label{H}
 H_m=F(m)-L/m=T_m(H_b),\qquad
 T_m(u)=\frac{L(b+1)}{ma^2(2m+1)}+r_m u,
\end{equation}
where the identity follows from~\eqref{rec}. A cluster near $1/k$
has limiting size $2-1/k$, so it needs limiting bonus $L/k$ to reach
weight three. Prescribe bonuses $H_m,Q_m$ just below and above $1/m$,
and $C_m,A_m$ just below and above $1/a$, where
\[
 Q_m=\frac{L/m-(m-1)H_m}{m},\quad C_m=H_m-Q_b,\quad A_m=H_m-H_b.
\]
Both pairings in Lemma~\ref{slots} earn limiting bonus $H_m$.
The corresponding cluster identities are
\begin{equation}\label{clusters}
 mQ_m+(m-1)H_m=L/m,\qquad aA_m+mC_m=L/a.
\end{equation}
Indeed, in $(2m+1)H_m-aH_b-mQ_b$ substitution gives coefficient
$(m+2)/a-a+m(b-1)/b=0$ on $H_b$ and constant
$L(b+1)/(ma^2)-mL/b^2=L/a$.

Write $D_m=mH_m$, $R_m=(m+1)H_m$ and define the slope
\begin{equation}\label{slope}
 S_m=\frac{C_m-Q_b}{1/a-1/b}=D_m+\frac{2(D_m-bQ_b)}{m-1}.
\end{equation}

\begin{lemma}\label{bounds}
For every integer $m\ge2$,
\begin{align}
 L/(2m+3)&<D_m<L/(2m),\qquad D_m<S_m<L/m,\label{D}\\
 mQ_m&>R_m>D_m>bQ_b>R_b>D_b.\label{chain}
\end{align}
Also $Q_2>D_2$.
\end{lemma}
\begin{proof}
With $U_m=L/(2m^2)$, subtraction gives
\begin{align*}
 U_m-T_m(U_b)&=\frac{L(3m^3+5m^2+2m-1)}{2m^2a^3(2m+1)}>0,\\
 mT_m(0)-L/(2m+3)&=\frac{L(m+2)}{a^2(2m+1)(2m+3)}>0.
\end{align*}
The increasing maps $T_m$ have slopes at most $4/15$. Thus iteration
of~\eqref{H} from zero stays between zero and $U$ and converges
uniformly to $H$. Now $T_m(0)\le H_m\le T_m(U_b)<U_m$ gives the
bounds on $D_m$.

We have $mQ_m-R_m=L/m-2D_m>0$ and $R_m>D_m$.
For $m\ge3$, $b\ge2m+3$ yields $bQ_b<L/b<D_m$.
For $m=2$, $H_6>L/90$ gives $6Q_6=L/6-5H_6<L/9<D_2$.
Applying the first two comparisons also at $b$ proves~\eqref{chain}.

By~\eqref{slope}, $D_m<S_m<(m+1)D_m/(m-1)$, with the last bound
at most $2D_m<L/m$ for $m\ge3$. Since $H_2\le T_2(U_6)=11L/135<L/12$,
we have $S_2<3D_2<L/2$ and $Q_2-D_2=L/4-5H_2/2>0$.
\end{proof}

Set $B(x)=Q_2$ for $x>1/2$. The intervals $(1/b,1/m]$ for $m\in\levels$
partition $(0,1/2]$. On each put
\begin{equation}\label{bonus}
 B(x)=
 \begin{cases}
 Q_b+S_m(x-1/b),&1/b<x\le1/a,\\
 H_m-\min\{H_b,R_b(1/m-x)\},&1/a<x\le1/m.
 \end{cases}
\end{equation}
The subtracted term reserves bonus for the rest of the slot.

\begin{lemma}\label{density}
The bonus is positive and nondecreasing. For $m\in\levels$ the value
and right limit are $H_m,Q_m$ at $1/m$ and $C_m,A_m$ at $1/a$.
The density
$\rho(x)=B(x)/x$ satisfies the following bounds.
\begin{enumerate}
\item On $(1/b,1/a]$ it increases from the right limit $bQ_b$ to
$aC_m<R_m$, with
\begin{equation}\label{cut}
 \rho(1/(m+2))-D_m=\frac{m-2}{m(m-1)}(D_m-bQ_b)\ge0.
\end{equation}
\item On $(1/a,1/m]$ we have $D_m\le\rho(x)\le R_m$.
\item Below or at $1/m$ we have $\rho(x)\le R_m$. Above $1/m$
we have $\rho(x)\ge D_m$, strengthened to $\rho(x)\ge mQ_m$ for $m\ge6$.
\end{enumerate}
\end{lemma}
\begin{proof}
Both pieces are nondecreasing. At $1/a$ the value is $C_m$ and
the right limit is $A_m>C_m$ since $R_b/b>H_b$ and $Q_b>H_b$.
At $1/m$ the value is $H_m$ and the right limit is $Q_m>H_m$
by~\eqref{chain}, including at $1/2$. Each first piece starts with
positive right limit.

On the first piece $\rho(x)=S_m+(Q_b-S_m/b)/x$ increases since
$S_m>D_m>bQ_b$. Its maximum is $aC_m<aH_m=R_m$.
Substitution of~\eqref{slope} gives~\eqref{cut}. On the second piece
$B(x)\le H_m$ gives the upper bound, while $D_m>R_b$ gives
\[
 \rho(x)\ge R_b+(H_m-R_b/m)/x\ge D_m.
\]
The upper bounds combine since $R_b<R_m$. For the lower bounds
start above $1/2$, where $\rho(x)\ge Q_2>D_2$. If the bound $D_m$
holds above $1/m$, part~2 extends it down to just above $1/a$.
Since $D_m>bQ_b$, part~1 then gives the bound $bQ_b>D_b$ everywhere
above $1/b$, completing the induction.
\end{proof}

\section{Weight in a global bin}

\begin{lemma}\label{slotbound}
For $m\in\levels$, if $\sigma(Y)<1/m$ then $B(Y)<H_m$.
\end{lemma}
\begin{proof}
Induct on $|Y|$ simultaneously for all levels. The empty case is clear.
If some $x>1/a$ occurs, the remaining load is below $1/m-x<1/b$.
Its bonus is strictly below both $H_b$ by induction and $R_b(1/m-x)$
by Lemma~\ref{density}. Their minimum equals $H_m-B(x)$.

Otherwise let $t$ count items above $1/b$. If $t=0$ then
$B(Y)\le R_b/m<H_m$. If $t=1$, the unique such item $x$ gives,
since $S_m>R_b$ and $x\le1/a$,
\[
 B(Y)\le Q_b+S_m(x-1/b)+R_b(1/m-x)\le C_m+R_b/b<H_m.
\]
If $t\ge2$, smaller items have density at most $R_b<S_m$ and each
larger item contributes $S_m x+Q_b-S_m/b$ with negative intercept.
Using $1/m=1/a+1/b$ gives
\[
 B(Y)\le S_m\sigma(Y)+t(Q_b-S_m/b)
 <S_m/m+2(Q_b-S_m/b)=H_m.
\]
\end{proof}

\begin{corollary}\label{bin}
Every feasible bin $Y$ satisfies $w(Y)<L+F(2)/2$.
\end{corollary}
\begin{proof}
Without an item above $1/2$ the bonus is at most
$R_2=D_2+H_2<Q_2+H_2$. Otherwise that item earns $Q_2$ and leaves
load below $1/2$. The remaining bonus is below $H_2$ by Lemma~\ref{slotbound}.
Thus~\eqref{clusters} gives
$w(Y)<L+Q_2+H_2=L+(L/2+H_2)/2=L+F(2)/2$.
\end{proof}

\section{Minimal obstructions to two bins}

Call a multiset an \emph{obstruction} if it cannot be packed into two bins.

\begin{proposition}\label{obstruction}
Every obstruction has weight at least three.
\end{proposition}

By positivity it suffices to consider an inclusion-minimal obstruction
$X$. Write $n=|X|$ and $\sigma(X)=2-d$. If $d\le0$, the linear weight
already suffices. Suppose $d>0$. Removing any item $x$ leaves a packing
in two bins. Both loads exceed $1-x$, since otherwise $x$ could be
reinserted. Thus $2-d-x>2-2x$. The remainder also has total size above
one, since $x$ fits alone. Consequently
\begin{equation}\label{item}
 d<x<1-d\quad(x\in X),\qquad 0<d<1/2.
\end{equation}
Choose the unique $m\in\levels$ with $1/b<d\le1/m$. Our goal is
\begin{equation}\label{goal}
 B(X)\ge Ld.
\end{equation}

\begin{lemma}\label{low}
If $d\le1/(m+2)$, then~\eqref{goal} holds.
\end{lemma}
\begin{proof}
For $m+2\le u\le b$ we have
\[
 S_m+(Q_b-S_m/b)u\ge\frac{L}{2u-1}.
\]
At $u=m+2$ the left side is at least $D_m>L/(2m+3)$
by~\eqref{cut} and~\eqref{D}. At $u=b$ it is $bQ_b>L/(2b-1)$
since $Q_b>H_b$ and $bQ_b+(b-1)H_b=L/b$.
The inequality follows by affinity on the left and convexity on the right.

Taking $u=1/d$ gives $\rho(d)\ge Ld/(2-d)$. Items up to $1/a$
have density at least $\rho(d)$ by~\eqref{item} and Lemma~\ref{density}.
Larger ones have density at least $D_m>L/(2m+3)\ge Ld/(2-d)$.
Summing over total size $2-d$ proves~\eqref{goal}.
\end{proof}

Henceforth assume
\begin{equation}\label{range}
 1/(m+2)<d\le1/m.
\end{equation}
Every item has density at least $D_m$ by~\eqref{cut} and
Lemma~\ref{density}. Write $e_m(x)=B(x)-D_m x$ for its nonnegative
excess. Then~\eqref{goal} is equivalent to
\begin{equation}\label{target}
 \sum_{x\in X}e_m(x)\ge G_m(d),\qquad G_m(d)=Ld-D_m(2-d).
\end{equation}
Since $G_m$ increases, \eqref{clusters} and~\eqref{D} give
\begin{align}
 G_m(d)&\le G_m(1/m)=m(Q_m-H_m)=:E_m,\label{E}\\
 E_m&=L/m-(2m-1)H_m<\frac{4L}{m(2m+3)}<\frac{2L}{m^2}.\label{smallE}
\end{align}

\subsection{Consecutive gaps at most the deficit}

Order the sizes as $x_1\le\cdots\le x_n$. No subset sum belongs to
$[1-d,1]$, since that subset and its complement would both fit.
Call a subset \emph{light} if its sum is below $1-d$ and \emph{heavy}
if above one. Complementation interchanges the two classes.

\begin{lemma}\label{threshold}
If $x_{i+1}-x_i\le d$ for all $i<n$, then $n=2k-1$ for some $k\ge2$,
and a subset is heavy exactly when it has at least $k$ items.
Moreover $x_k>1/k$ and $d<1/k$.
\end{lemma}
\begin{proof}
For fixed cardinality $j$, start at indices $1,\ldots,j$.
Move the last index to $n$ one step at a time, then the penultimate
to $n-1$, and so on until reaching $n-j+1,\ldots,n$.
Each increase in the sum is at most $d$, whereas a heavy sum exceeds
a light sum by more than $d$. Thus the minimum and maximum sums,
and hence all sums of this cardinality, lie on the same side of
the forbidden interval.

Let $k$ be the smallest heavy cardinality. Positivity gives the threshold,
and singletons are light. Taking complements at cardinalities $k-1$ and
$k$ gives $n-k+1\ge k$ and $n-k\le k-1$, respectively. Thus $n=2k-1$.
The first $k$ items sum to more than one, so $x_k>1/k$.
The last $k-1$ each exceed $1/k$, giving $2-d>1+(k-1)/k$.
\end{proof}

\begin{lemma}\label{smallgap}
Under the hypothesis of Lemma~\ref{threshold}, \eqref{goal} holds.
\end{lemma}
\begin{proof}
Since $1/(m+2)<d<1/k$, we have $k\le a$.
If $k=a$, at least $a$ items exceed $1/a$ and earn at least $A_m$
each. The remaining $m$ earn at least $B(d)$ each. As $1/b<d<1/a$,
\eqref{clusters} and~\eqref{D} yield
\[
 B(X)\ge aA_m+m\bigl(C_m-S_m(1/a-d)\bigr)
 =L/a-mS_m(1/a-d)\ge Ld.
\]
If $k\le m$ and $m\ge6$, the largest $k$ items each exceed $1/k\ge1/m$.
Their total size exceeds one and their densities are at least $mQ_m$.
Their combined excess is therefore at least $mQ_m-D_m=E_m$,
which suffices by~\eqref{E}.

For $k=m=2$, two of the three items earn $Q_2$ each. We have
$H_2-B(d)\le L(1/2-d)$. Indeed, for $d\le1/3$ use $H_2<L/12$
from the proof of Lemma~\ref{bounds}. For $d>1/3$ use~\eqref{bonus}
and $R_6<D_2<L$. Thus $B(X)\ge2Q_2+B(d)\ge L/2-L(1/2-d)=Ld$.
\end{proof}

\subsection{A consecutive gap larger than the deficit}

If $x_{i+1}-x_i>d$ for some $i$, then $x_i>d$ forces the largest
item $y=x_n$ to satisfy
\begin{equation}\label{y}
 2d<y<1-d,\qquad d<1/3.
\end{equation}

\begin{lemma}\label{largegap}
Under~\eqref{range} and~\eqref{y}, if $m=2$ or $m\ge42$ then
$e_m(y)\ge G_m(d)$.
\end{lemma}
\begin{proof}
For $m=2$ we have $y>2d>1/2$, so
\[
 e_2(y)-G_2(d)>Q_2+D_2-Ld>Q_2+D_2-L/3=3H_2/2-L/12>0,
\]
using $H_2>L/14$ from~\eqref{D}.

For $m\ge42$ write $m=p(p+1)$ with preceding level $p\ge6$.
Then $y>2/(m+2)>1/m$. For $y\le1/(p+1)$,
\[
 e_m(y)=Q_m-H_m+(S_p-D_m)(y-1/m)
\]
with $S_p>D_p$. For $y>1/(p+1)$ the density is at least $D_p$.
Thus in both cases, by~\eqref{D},
\begin{align*}
 e_m(y)&\ge(D_p-D_m)(y-1/m)\\
 &>\frac{L}{m^2}\left(\frac{m}{2p+3}-\frac12\right)\frac{m-2}{m+2}.
\end{align*}
Since $m\ge7p$, $2p+3\le5p/2$ and $(m-2)/(m+2)\ge10/11$,
the factor multiplying $L/m^2$ is at least
$(14/5-1/2)10/11=23/11>2$. Apply~\eqref{smallE} and~\eqref{E}.
\end{proof}

\begin{lemma}\label{six}
Under~\eqref{range} and~\eqref{y}, if $m=6$ then
$\sum_{x\in X}e_6(x)\ge G_6(d)$.
\end{lemma}
\begin{proof}
Here $1/8<d\le1/6$ and $y>1/4$. Put $t=H_6-1/60>0$ by~\eqref{D}.
For the computations below, \eqref{H} and~\eqref{slope} give
\[
 H_2=\frac7{60}+\frac4{15}H_6,\quad
 Q_6=\frac1{24}-\frac56 H_6,\quad
 S_2=\frac15+\frac{58}{5}H_6.
\]
If $y>1/2$, then $Q_2>D_2>6Q_6$ gives $e_6(y)\ge Q_2-D_6>E_6$.
If $1/3<y\le1/2$, then
\[
 e_6(y)=\max\{A_2-D_6y,\ H_2-R_6(1/2-y)-D_6y\}.
\]
The first term decreases and the second increases. They agree at
$y=1/2-H_6/R_6=5/14$, so
\[
 e_6(y)-E_6\ge A_2-\tfrac5{14}D_6-E_6
 =\frac{13}{6300}+\frac{853}{105}t>0.
\]

Suppose finally that $2d<y\le1/3$. For every $x\in(1/6,1/3]$,
\begin{equation}\label{affine}
 e_6(x)=Q_6-H_6+(S_2-D_6)(x-1/6).
\end{equation}
Since $S_2>D_6$, we have
\[
 e_6(y)>J(d):=Q_6-H_6+(S_2-D_6)(2d-1/6).
\]
The difference $J(d)-G_6(d)$ has slope $2S_2-3D_6-L<0$ by~\eqref{D}.
For $d\le2/13$, nonnegativity of the other excesses gives
\begin{align*}
 \sum_{x\in X}e_6(x)-G_6(d)
 &>J(d)-G_6(d)\ge J(2/13)-G_6(2/13)\\
 &=\frac{37}{5850}+\frac{301}{30}t>0.
\end{align*}

For $d>2/13$ we need a second item above $1/6$. Indeed, $y>2d$
and the other $n-1$ items all exceed $d$, so
\[
 2-d>(n+1)d,\qquad n+2<2/d<13.
\]
Thus $n\le10$. Also $2d<y\le1/3$ forces $d<1/6$.
If every item other than $y$ were at most $1/6$, we would obtain
\[
 11/6<2-d=\sigma(X)\le1/3+9/6=11/6.
\]
Hence a distinct item $x'$ lies in $(1/6,1/3]$. By~\eqref{affine}
it contributes at least $Q_6-H_6$. Adding the two contributions
and using the negative slope again yields
\begin{align*}
 \sum_{x\in X}e_6(x)-G_6(d)
 &\ge e_6(y)+e_6(x')-G_6(d)\\
 &>J(d)+Q_6-H_6-G_6(d)\\
 &\ge J(1/6)+Q_6-H_6-G_6(1/6)\\
 &=\frac1{225}+\frac{124}{15}t>0.
\end{align*}
This proves~\eqref{target} throughout the remaining range.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{obstruction}]
After reduction to a minimal obstruction with $d>0$, Lemma~\ref{low}
leaves only~\eqref{range}. If all gaps are at most $d$,
Lemma~\ref{smallgap} proves~\eqref{goal}. Otherwise~\eqref{y} holds.
Lemma~\ref{largegap} and nonnegativity of the other excesses give
\eqref{target} for $m=2$ and $m\ge42$, and Lemma~\ref{six} gives it
for $m=6$. Thus $w(X)\ge L(2-d)+Ld=3$ in all cases.
\end{proof}

\section{The price of clustering}

\begin{lemma}\label{cluster}
If $\OPT(X)=q\ge3$, then $w(X)\ge q$.
\end{lemma}
\begin{proof}
Fix an optimal packing into $q$ bins. The union of any three bins is
an obstruction, since repacking it into two would reduce the cost.
By Proposition~\ref{obstruction} each such union has weight at least
three. Summing over triples counts each item once for every choice
of two bins other than its own. Hence
\[
 \binom{q-1}{2}w(X)\ge3\binom q3=q\binom{q-1}{2}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Lemma~\ref{cluster} to each cluster and Corollary~\ref{bin}
to the bins of a global optimum. For every admissible partition,
\[
 \sum_{X\in\mathcal C}\OPT(X)\le w(I)<\bigl(L+F(2)/2\bigr)\OPT(I).
\]
Proposition~\ref{lower} gives the matching lower bound even for
cluster optima three. Strictness proves nonattainment.

For the decimal bounds put $M=1806\cdot1807=3263442$ and
\[
 \Phi(u)=L+\tfrac12\bigl(L/2+T_2(T_6(T_{42}(T_{1806}(u))))\bigr).
\]
By~\eqref{H} and~\eqref{D}, $P_3=\Phi(H_M)$, where
$0<H_M<U_M=L/(2M^2)$ and $\Phi$ increases. With
$N=193558827736190688807$, rational substitution gives
\begin{align*}
 10^{20}\Phi(0)-N&=\frac{150521440165946683}{708648359825882931},\\
 10^{20}\Phi(U_M)-N&=\frac{563816994869018687531443}{1156316410343449522054251}.
\end{align*}
Both remainders lie strictly between zero and one.
\end{proof}

\subsection*{Discussion}
The recurrence has an extremal interpretation at every $m\in\levels$.
The supremum of finite system values at $m$ equals $F(m)$.
Indeed, Proposition~\ref{lower} gives one direction. For the other,
each slot has weight below $L/m+H_m=F(m)$ by Lemma~\ref{slotbound},
while each cluster has weight at least three by Lemma~\ref{cluster}.
Summing over the two partitions of the same items proves the claim.

\bibliographystyle{plain}
\bibliography{refs}

@inproceedings{azar2019,
  author    = {Azar, Yossi and Emek, Yuval and van Stee, Rob and Vainstein, Danny},
  title     = {The price of clustering in bin-packing with applications to bin-packing with delays},
  booktitle = {The 31st {ACM} Symposium on Parallelism in Algorithms and Architectures},
  pages     = {1--10},
  publisher = {Association for Computing Machinery},
  year      = {2019},
  doi       = {10.1145/3323165.3323180},
  note      = {\url{https://doi.org/10.1145/3323165.3323180}}
}

@article{epstein2021,
  author  = {Epstein, Leah},
  title   = {On bin packing with clustering and bin packing with delays},
  journal = {Discrete Optimization},
  volume  = {41},
  pages   = {100647},
  year    = {2021},
  doi     = {10.1016/j.disopt.2021.100647},
  eprint  = {1908.06727},
  archivePrefix = {arXiv},
  note    = {\url{https://doi.org/10.1016/j.disopt.2021.100647}.
             Preprint at \href{https://arxiv.org/abs/1908.06727}{arXiv:1908.06727}}
}

@article{epstein2022,
  author  = {Epstein, Leah},
  title   = {Open-end bin packing: {New} and old analysis approaches},
  journal = {Discrete Applied Mathematics},
  volume  = {321},
  pages   = {220--239},
  year    = {2022},
  doi     = {10.1016/j.dam.2022.07.003},
  note    = {\url{https://doi.org/10.1016/j.dam.2022.07.003}}
}

@article{epstein2023,
  author  = {Epstein, Leah},
  title   = {Several methods of analysis for cardinality constrained bin packing},
  journal = {Theoretical Computer Science},
  volume  = {942},
  pages   = {213--229},
  year    = {2023},
  doi     = {10.1016/j.tcs.2022.11.034},
  note    = {\url{https://doi.org/10.1016/j.tcs.2022.11.034}}
}
\end{document}